\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=28mm,top=28mm,bottom=28mm,headheight=15pt]{geometry}
\usepackage{fancyhdr}
\usepackage[hidelinks,pdfauthor={Sultan Zhanakhmetov},pdftitle={Odd Bernoulli Polynomials Are Morse}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\overline{\mathbb F}_2}
\newcommand{\OO}{\mathcal O}
\newcommand{\res}[1]{\overline{#1}}
\newcommand{\modv}{\pmod{v>1}}
\newcommand{\disc}{\operatorname{disc}}

\newcommand{\eqn}[1]{\eqref{#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Odd Bernoulli Polynomials Are Morse\par}
\vspace{13pt}
{\large Sultan Zhanakhmetov\par}
\vspace{3pt}
{\small\href{mailto:sultan.zhanakhmetov@gmail.com}{\texttt{sultan.zhanakhmetov@gmail.com}}\par}
\vspace{8pt}
24 December 2026, revised 27 December 2026
\end{center}
\begin{abstract}
We prove that for every odd integer $m\ge3$ the $m-1$ critical points of the Bernoulli polynomial $B_m$ are simple and have pairwise distinct critical values. Equivalently, for each complex number $c$, the polynomial $B_m(X)-c$ has at most one multiple root, necessarily double. The geometric monodromy group is therefore $S_m$. We also give a Diophantine consequence for equations in separated variables. The proof of the Morse property is local at $2$. At a nonintegral critical point we compare two Newton polygons. Within an integral residue class we show that the cancellation forced by the critical point equation cannot persist in the critical value. To distinguish different classes we recover the residue of a critical point from its value when $4\mid m-1$. When $m-1\equiv2\pmod4$, a normalized trace of the two values in a class plays the same role, with a separate argument for the split classes.
Theorem~\ref{main} (the Morse property) has been formally verified in Lean~4 with Mathlib. The formalization is publicly available.
\end{abstract}
\noindent{\small\textit{2020 Mathematics Subject Classification.} Primary 11B68. Secondary 11S05, 12D10.}

\section{Introduction}
We use the normalization
\[
 \frac{te^{Xt}}{e^t-1}=\sum_{j\ge0}B_j(X)\frac{t^j}{j!},
 \qquad B_j=B_j(0),\qquad B_1=-\frac12.
\]
A polynomial of degree $m\ge2$ over a field of characteristic zero is \emph{Morse} if its derivative has $m-1$ distinct roots in an algebraic closure and the values at those roots are pairwise distinct.

\begin{theorem}\label{main}
For every even integer $N\ge2$, the polynomial $B_{N+1}$ is Morse. In particular, if $\alpha,\beta\in\C$ satisfy
\[
 B_N(\alpha)=B_N(\beta)=0,\qquad B_{N+1}(\alpha)=B_{N+1}(\beta),
\]
then $\alpha=\beta$.
\end{theorem}

The identity $B_{N+1}'=(N+1)B_N$ identifies the critical points. Their simplicity is known from Dilcher's theorem \cite[Theorem 2]{D}. For completeness we give a direct local proof as part of the analysis of the residue classes. Reflection about $1/2$ changes the sign of $B_{N+1}$. Since $B_{N+1}$ has no multiple root, a critical value cannot be zero. Thus reflection separates the values at $\alpha$ and $1-\alpha$. To prove the theorem one must also separate points belonging to different reflection pairs.

In the discussion following Theorem 5.8 of \cite{KT}, Kreso and Tichy discuss the possibility that each critical value of a Bernoulli or Euler polynomial occurs at most twice. Theorem~\ref{main} gives the stronger bound of one for Bernoulli polynomials of odd degree. We make no assertion here about even degrees or Euler polynomials. The number of simple zeros of shifted Bernoulli and Euler polynomials is also studied by Gy\H{o}ry and Pint\'er \cite{GP}.

\begin{corollary}\label{shift}
Let $m\ge3$ be odd. For every $c\in\C$, the polynomial $B_m(X)-c$ has either $m$ simple roots or one double root and $m-2$ simple roots. Exactly $m-1$ values of $c$ give the second possibility. The polynomial
\[
 D_m(T)=\disc_X(B_m(X)-T)
\]
has degree $m-1$ and is squarefree over $\Q$.
\end{corollary}
\begin{proof}
A multiple root of the shift is a critical point with value $c$. Simplicity of the derivative roots makes its multiplicity exactly two. By Theorem~\ref{main} each of the $m-1$ critical points gives a different $c$. Since $B_m$ is monic, the resultant formula gives
\[
 D_m(T)=(-1)^{m(m-1)/2}m^m
 \prod_{B_{m-1}(\alpha)=0}\bigl(B_m(\alpha)-T\bigr).
\]
Indeed, interchanging the two polynomials in the resultant has sign $(-1)^{m(m-1)}=1$. This proves both claims about $D_m$.
\end{proof}

\paragraph{Plan of proof.}
We partition the roots of $B_N$ according to their $2$-adic valuations and residues. We first prove simplicity directly. We then compare two points in each part of the partition. The last step compares different integral residue classes. The argument does not require irreducibility of $B_N$ over $\Q$ or a hypothesis on its Galois group. Section~\ref{formal} records the precise Lean statement and explains how the formal proof recovers a residue class containing two critical points.

\section{Dyadic preliminaries}
Write
\[
 N=Mw,\qquad M=2^a,\qquad a\ge1,\qquad w\text{ odd},
 \qquad H=2B_N,\qquad G=2B_{N+1}.
\]
Here $H$ and $G$ denote polynomials, and $G'=(N+1)H$. Since their coefficients are rational, a coincidence of complex critical values would persist under an embedding of the splitting field of $H$ into $\overline{\Q}_2$. We work in this algebraic closure with $v(2)=1$ and $v(0)=+\infty$.

Let $K=\Q_2^{\mathrm{nr}}$ be the maximal unramified extension inside $\overline{\Q}_2$. Its valuation ring $\OO$ is henselian, with value group $\mathbb Z$ for $K^\times$ and residue field $\F$. A bar denotes reduction of any integral element. For $b\in\F$ let $[b]$ be its Teichm\"uller lift, the unique root of unity of odd order lifting $b$ if $b\ne0$, with $[0]=0$. We use $u\equiv v_0\modv$ to mean $v(u-v_0)>1$. Ordinary congruences modulo $2^r$ mean valuation at least $r$.

\subsection{Reductions and translation}
By von Staudt--Clausen, $2B_j$ is a $2$-adic unit for every positive even $j$. Also $2B_1=-1$, and $B_j=0$ for odd $j>1$. The expansion
\[
 2B_m(X)=\sum_{j=0}^m\binom mj 2B_j X^{m-j}
\]
has integral coefficients. For $m>0$ it yields
\begin{equation}\label{red}
 2B_m(X)\equiv
 \begin{cases}
 X^m+(X+1)^m,&m\ \text{even},\\
 X^m+X(X+1)^{m-1}+X^{m-1},&m\ \text{odd}
 \end{cases}\pmod2.
\end{equation}
Indeed, $2B_0\equiv0$ and $2B_j\equiv1$ for $j=1$ and for all positive even $j$. In $\mathbb F_2[X]$ we have
\[
 \sum_{\substack{2\le j\le m\\j\ {\rm even}}}
 \binom mj X^{m-j}
 = X^m+
 \begin{cases}
 (X+1)^m,&m\ \text{even},\\
 X(X+1)^{m-1},&m\ \text{odd}.
 \end{cases}
\]
This follows by writing $(X+1)^{2r}=(X^2+1)^r$ and, in odd degree, multiplying by $X+1$. The contribution of $j=1$ is $mX^{m-1}$, giving \eqn{red}.

Set $T_j(X)=X^j+(X+1)^j$. The generating function gives the duplication identity
\[
 2B_m(X)=2^m\bigl(B_m(X/2)+B_m((X+1)/2)\bigr)
 =\sum_{j=0}^m\binom mj 2^jB_jT_{m-j}(X).
\]
For $j\ge4$ the coefficients $2^jB_j$ have valuation at least $j-1$, and $B_3=0$. Thus for $m\ge2$ we have the coefficientwise identity
\begin{equation}\label{dup}
 2B_m(X)\equiv T_m(X)-mT_{m-1}(X)
       +\frac23\binom m2T_{m-2}(X)\pmod4.
\end{equation}
For any center $x$, the translation coefficients are
\begin{equation}\label{trans}
 [Z^j]\,2B_m(x+Z)=\binom mj 2B_{m-j}(x).
\end{equation}
This follows either by differentiating or by multiplying the generating function by $e^{Zt}$.

\subsection{Binomial valuations}
For $1\le j\le M$,
\begin{equation}\label{bin}
 v\binom Nj=a-v_2(j).
\end{equation}
Indeed, $\binom Nj=(N/j)\binom{N-1}{j-1}$, and the last $a$ binary digits of $N-1$ are ones. Hence the last binomial coefficient is odd by Lucas' congruence. The parity rule also follows by expanding $(1+X)^n$ over $\mathbb F_2$ as the product of $1+X^{2^s}$ over the nonzero binary digits of $n$. In particular, $M\nmid j$ implies $\binom Nj$ is even for all $0\le j\le N$.
For $2\le j\le M$,
\begin{equation}\label{binplus}
 v\binom{N+1}j=a-v_2(j(j-1)).
\end{equation}
Use $\binom{N+1}j=((N+1)/j)\binom N{j-1}$ and \eqn{bin}.

\subsection{The partition of the roots}
Equation \eqn{red} gives
\[
 \res H(X)=\bigl(X^w+(X+1)^w\bigr)^M.
\]
The polynomial inside parentheses has degree $w-1$, since $w$ is odd. Its roots are precisely the distinct elements $b=1/(\eta-1)$ with $\eta^w=1$, $\eta\ne1$ in $\F$. None is $0$ or $1$. For each such $b$ fix
\begin{equation}\label{lift}
 x=\frac1{\xi-1},\qquad \xi=[\eta],\qquad
 U=x^N=(x+1)^N,\qquad t=b(b+1).
\end{equation}
In particular, $x,x+1,U$ are units in $\OO$. Since $x/[b]\in1+2\OO$ and $N$ is even,
\begin{equation}\label{unit}
 U\equiv[b^N]\pmod4.
\end{equation}

The last unit coefficient of $H$ is at index $N-M$, and its leading coefficient is $2$. The segment from $(N-M,0)$ to $(N,1)$ is a Newton edge since all intermediate coefficients have valuation at least one. It accounts for exactly $M$ roots of valuation $-1/M$. For any finite extension $L/K$, the value group is $(1/e)\mathbb Z$ with $e$ the ramification index, which divides $[L:K]$. In particular, adjoining a root of valuation $-1/M$ gives a degree divisible by $M$. Hence they form a single irreducible factor of degree $M$ and are simple in characteristic zero.

For each $b$ in \eqn{lift}, the first unit coefficient of $H(x+Z)$ is at index $M$. The descending part of its Newton polygon therefore accounts for exactly $M$ roots of positive valuation, counted with multiplicity. If the constant coefficient vanishes, zeros at the origin are included in this count. More explicitly, if $Z^r$ is the exact power of $Z$ dividing $H(x+Z)$, the lower polygon starts at index $r$. All coefficients before $M$ have positive valuation when nonzero, and all coefficients after $M$ have nonnegative valuation. The negative slopes therefore have total horizontal length $M-r$, and the root $Z=0$ contributes $r$ more. Thus the total is $M+(w-1)M=N$. If $w=1$ only the nonintegral part occurs.

The monic product of $Z-u$ over the $M$ roots $u$ of positive valuation belongs to $\OO[Z]$. Indeed, the class is invariant under the absolute Galois group of $K$ by uniqueness of the extended valuation, and all elementary symmetric functions are integral. Division by this monic polynomial leaves a quotient in $\OO[Z]$ with unit constant coefficient, since the monic factor reduces to $Z^M$ and the coefficient at $M$ is a unit.

\section{Integral classes and simplicity}\label{classes}
We establish the local factorizations before comparing values. This also gives a direct proof of the simplicity needed in the argument.

\subsection{The case \texorpdfstring{$4\mid N$}{4 divides N}}
Both $N$ and $\binom N2$ are even, with $4\mid N$. Hence \eqn{dup} gives $H(x)\equiv2U\pmod4$. The Newton polygon of $H(x+Z)$ has an edge from $(0,1)$ to $(M,0)$ because every coefficient of index less than $M$ is divisible by two. Thus the $M$ roots $x+u$ in this class satisfy $v(u)=1/M$. As before the denominator forces a single irreducible factor of degree $M$ over $K$, which is separable.

\subsection{The quadratic classes}\label{quadratic}
Suppose $M=2$ and there is an integral class. Then $N\ge6$. Write
\[
 H(x+Z)=\sum H_jZ^j,\qquad G(x+Z)=\sum G_jZ^j.
\]
The local factorization has the form
\[
 H(x+Z)=(Z^2-SZ+P)V(Z),\qquad
 V(Z)=\sum V_jZ^j\in\OO[Z],
\]
where $V_0$ is a unit and $S,P\in2\OO$. Thus $S=u_1+u_2$ and $P=u_1u_2$ for the two roots $x+u_1,x+u_2$ in the class.

\begin{lemma}\label{SP}
In the notation of \eqn{lift}, the two coefficients satisfy
\begin{equation}\label{sp}
 \res{S/2}=t+1,\qquad \res{P/2}=t^2+t+1.
\end{equation}
\end{lemma}
\begin{proof}
We first compute
\begin{equation}\label{h012}
 \res{\frac{H_0}{2U}}=1+\frac1t+\frac1{t^2},\qquad
 \res{\frac{H_1}{2U}}=\frac{t+1}{t^2},\qquad
 \res{\frac{H_2}{U}}=\frac1{t^2}.
\end{equation}
For the first identity use \eqn{dup}, $T_N(x)=2U$, and
\[
 \res{T_{N-1}(x)/U}=\frac1b+\frac1{b+1}=\frac1t,
 \qquad \res{T_{N-2}(x)/U}=\frac1{t^2}.
\]
Here both $N/2$ and $\binom N2$ are odd. For the second identity use $H_1=N\cdot 2B_{N-1}(x)$ and the odd case of \eqn{red}, which gives
\[
 \res{2B_{N-1}(x)/U}
 =\frac1b+\frac{b}{(b+1)^2}+\frac1{b^2}
 =\frac{t+1}{t^2}.
\]
The even case of \eqn{red} and \eqn{trans} give the third identity.

The reduction of $H(x+Z)$ is a square. Dividing this reduction by $Z^2$ leaves a square, so $V_1$ is even. Comparing coefficients gives
\[
 H_0=PV_0,\qquad H_1=-SV_0+PV_1,\qquad H_2=V_0-SV_1+PV_2.
\]
Thus $H_2\equiv V_0\pmod2$, and
\begin{equation}\label{HP}
 H_0\equiv PH_2\pmod4,\qquad H_1\equiv-SH_2\pmod4.
\end{equation}
Dividing each congruence by two and using \eqn{h012} proves \eqn{sp}.
\end{proof}

If $t^2+t+1\ne0$, then $v(P)=1$. The quadratic is Eisenstein over $K$. We call this a \emph{ramified class}. If $t^2+t+1=0$, then $v(P)\ge2$ and $v(S)=1$, because $t+1\ne0$. The polynomial
\[
 Y^2-(S/2)Y+P/4
\]
has two distinct roots modulo two in $\F$. By Hensel's lemma they lift to distinct roots in $\OO$. Thus both $u_i$ belong to $2\OO$. We call this a \emph{split class}. This proves simplicity in every case.

\section{Nonintegral critical points}
For $m\ge0$ let
\[
 P_m(Y)=2Y^mB_m(1/Y)=\sum_{j=0}^m\binom mj 2B_jY^j.
\]
Here $P_0=2$. These reciprocal polynomials will be used only in this section.

\begin{lemma}\label{recip}
If $v(y)=1/M$, then for every $m\ge0$,
\[
\begin{aligned}
 v(P_m(y))&=2^{v_2(m)}/M &&\text{if }m>0\text{ and }M\nmid m,\\
 v(P_m(y))&\ge1 &&\text{if }M\mid m,\\
 v(P_m(y))&=1 &&\text{if }2M\mid m.
\end{aligned}
\]
In particular $v(P_m(y))=1/M$ for odd $m$, and $v(P_m(y))\ge1/M$ for every $m$.
\end{lemma}
\begin{proof}
For $m>0$ the least positive $j$ with $\binom mj$ odd is $r=2^{v_2(m)}$. At this index $2B_r$ is a unit, including $r=1$. If $r<M$, the term of index $r$ has valuation $r/M<1$. Every earlier term has valuation at least one and every later term has valuation at least $(r+1)/M$. If $M\mid m$, all terms of index $1\le j<M$ have valuation greater than one and terms with $j\ge M$ have valuation at least one. If $2M\mid m$, the term at $M$ also has valuation greater than one, so the constant term $2$ is uniquely minimal. This includes the constant polynomial $P_0$.
\end{proof}

For a nonintegral root $\alpha$ we have
\[
 v(G(\alpha))=(N+1)v(\alpha)+v(P_{N+1}(1/\alpha))=-w.
\]
Every integral critical point has integral value under $G$. It remains in this section to distinguish two nonintegral points.

\begin{lemma}\label{dist}
For distinct nonintegral roots $\alpha,\beta$ of $H$, set $u=(\beta-\alpha)/\alpha$. Then
\begin{equation}\label{ed}
 e=v(u)=2^{-i}-M^{-1}\qquad\text{for some }0\le i<a.
\end{equation}
\end{lemma}
\begin{proof}
First we show $e>0$. For $y=1/\alpha$ or $1/\beta$, we have $P_N(y)=0$. The constant term and the term at $M$ both have valuation one, since $\binom NM$ is odd and $2B_M\equiv1\pmod2$ by von Staudt--Clausen. Every other term has larger valuation. After division by two the reduced equation is $1+\res{y^M/2}=0$, so $\res{y^M/2}=1$. Taking the ratio for the two choices of $y$ gives $\res{(\beta/\alpha)}^M=1$. The only $M$th root of unity in characteristic two is $1$, proving the claim.

Now write
\[
 \alpha^{-N}H(\alpha(1+Z))=\sum_{j=1}^N h_jZ^j,
 \qquad h_j=\binom NjP_{N-j}(1/\alpha).
\]
For $1\le j<M$ put $s=v_2(j)$. Since $v_2(N-j)=s$, \eqn{bin} and Lemma~\ref{recip} give $v(h_j)=a-s+2^s/M$. At $j=M$, we have $2M\mid N-M$ and $\binom NM$ is odd. Consequently
\begin{equation}\label{hpowers}
 v(h_{2^s})=a-s+\frac{2^s}{M}\qquad(0\le s\le a).
\end{equation}
For $j>M$ we only need $v(h_j)\ge1$. If $M\nmid j$, the binomial coefficient is even. Otherwise $M\mid N-j$ and the inequality in Lemma~\ref{recip} applies. No divisibility of $N-j$ by $2M$ is needed in this last case.

At positive $e$, each nondyadic index $j<M$ gives a strictly larger term valuation than $2^{v_2(j)}$, and each $j>M$ gives a strictly larger valuation than $M$. At the powers of two the successive differences of the term valuations are
\[
 -1+2^s(e+1/M)\qquad(0\le s<a).
\]
They increase strictly with $s$. Since the sum vanishes at $u$, its minimum must be attained at least twice, so one of these differences is zero. This gives \eqn{ed}.
\end{proof}

\begin{proposition}\label{nonint}
Distinct nonintegral roots of $H$ have different values under $G$.
\end{proposition}
\begin{proof}
Keep the notation of Lemma~\ref{dist}. The linear term vanishes because $G'(\alpha)=0$. Write
\[
 \alpha^{-N-1}\bigl(G(\alpha(1+Z))-G(\alpha)\bigr)
 =\sum_{j=2}^{N+1}g_jZ^j,\qquad
 g_j=\binom{N+1}jP_{N+1-j}(1/\alpha).
\]
For even $j\le M$ the reciprocal polynomial has odd index. Hence the valuations at $Z=u$ for $j=2^s$ are
\[
 V_s=a-s+1/M+2^se,\qquad 1\le s\le a.
\]
For $1\le s<a$ the difference $V_{s+1}-V_s=-1+2^se$ is never zero. Indeed, if $i<a-1$ in \eqn{ed}, then $2^{-i-1}<e<2^{-i}$. If $i=a-1$, then $e=2^{-a}$ and every displayed difference is negative. The differences increase strictly, so the minimum is unique. When $a=1$ there is just one index.

For even $j\le M$ which is not a power of two, \eqn{binplus} and Lemma~\ref{recip} give $v(g_j)=a-s+1/M$ with $s=v_2(j)$. Since $j>2^s$, we have $v(g_ju^j)>V_s$. For odd $3\le j\le M$ use $s=v_2(j-1)$. This time $v(g_j)\ge a-s+1/M$, and again $j>2^s$. For every $j>M$,
\[
 v(g_ju^j)\ge 1/M+je>1/M+Me=V_a.
\]
The unique minimal term cannot cancel, proving the proposition.
\end{proof}

\section{Two points in one integral residue class}
For a center $y$ reducing to $b$, write
\[
 H(y+Z)=\sum h_jZ^j,\qquad G(y+Z)=\sum g_jZ^j.
\]
Here $b$ is one of the integral classes in \eqn{lift}. In particular $w>1$, so $N>M$. We first compare coefficients at the same index, then use the exact derivative relation
\begin{equation}\label{der}
 jg_j=(N+1)h_{j-1}\qquad(1\le j\le N+1).
\end{equation}

\begin{lemma}\label{ratio}
For $j=2^s$ with $1\le s\le a$, we have
\begin{equation}\label{ratioeq}
 v(h_j)=a-s,\qquad
 \res{g_j/h_j}=A_j,\qquad A_j=b+(b+1)^j.
\end{equation}
\end{lemma}
\begin{proof}
We calculate in $\F$ using $b^N=(b+1)^N$. The even case of \eqn{red} gives
\[
 \res{2B_{N-j}(y)}
 =\frac{b^N}{t^j}\bigl((b+1)^j+b^j\bigr)=\frac{b^N}{t^j}.
\]
The last equality uses that $j$ is a power of two. This proves the valuation claim by \eqn{bin}. The odd case gives
\begin{align*}
 \res{2B_{N+1-j}(y)}
 &= b^{N+1-j}+b(b+1)^{N-j}+b^{N-j}\\
 &=\frac{b^N}{t^j}\bigl((b+1)^{j+1}+b^{j+1}\bigr)
 =\frac{b^N}{t^j}A_j.
\end{align*}
Finally $\binom{N+1}j/\binom Nj=(N+1)/(N+1-j)$ is a unit of residue one. Taking this ratio before reduction proves \eqn{ratioeq}, even when both coefficients reduce to zero.
\end{proof}

\begin{proposition}\label{same}
If $\alpha\ne\beta$ are roots of $H$ with the same integral residue $b$, then $G(\alpha)\ne G(\beta)$.
\end{proposition}
\begin{proof}
Take $y=\alpha$ and let $z=\beta-\alpha$, $d=v(z)>0$. We have $h_0=g_1=0$. Put $\delta=v(2B_{N-1}(\alpha))$. This is finite by simplicity of $\alpha$ and is nonnegative by integrality. Then $v(h_1)=a+\delta$. The argument below allows every $\delta\ge0$.

\paragraph{Possible distances.}
For $2\le j<M$ the lower bound $v(h_j)\ge a-v_2(j)$ follows from \eqn{bin}. At a power of two it is an equality by Lemma~\ref{ratio}. For odd $j\ge3$ in this range, $a+jd>a-1+2d$, so index $2$ dominates it. For an even index which is not a power of two, the term at $2^{v_2(j)}$ has smaller valuation. Every $j>M$ gives valuation at least $jd>Md$. Thus the possible minimum in $H(\alpha+z)$ is among
\[
 a+\delta+d,\qquad a-s+2^sd\quad(1\le s\le a).
\]
The consecutive differences are $d-1-\delta$ and then $-1+2^sd$ for $1\le s<a$. They are strictly increasing. A repeated minimum is necessary, so
\begin{equation}\label{din}
 d=1+\delta\quad\text{or}\quad d=2^{-i}\quad(1\le i<a).
\end{equation}

\paragraph{The first distance.}
If $d=1+\delta$, then \eqn{der} gives $v(g_2z^2)=a-1+\delta+2d$. For $3\le j\le M$, \eqn{binplus} gives
\begin{align*}
 v(g_jz^j)-v(g_2z^2)
 &\ge (j-2)d+1-\delta-v_2(j(j-1))\\
 &=j-1-v_2(j(j-1))+(j-3)\delta>0.
\end{align*}
Indeed only one of $j,j-1$ is even, so $2^{v_2(j(j-1))}\le j<2^{j-1}$ for $j\ge3$. For $j>M$, the bound $v(g_jz^j)\ge jd$ suffices because
\[
 (M-1)d-(a-1+\delta)=M-a+(M-2)\delta>0.
\]
This includes $M=2$. The quadratic term is uniquely minimal, so the difference of values is nonzero.

\paragraph{The other distances.}
Suppose $d=1/k$ with $k=2^i$, $1\le i<a$. Exactly the terms of indices $k,2k$ in $H(\alpha+z)$ have the minimal valuation $L=a-i+1$. Dividing by $h_kz^k$ and reducing yields
\[
 \res{\frac{h_{2k}z^{2k}}{h_kz^k}}=-1.
\]
For $G(\alpha+z)-G(\alpha)$ the lower bounds at the powers of two are $a-s+2^sd$, with minimum $L$ at $k,2k$. Every nondyadic index $2\le j\le M$ gives a strictly larger valuation. In fact, for even $j$ put $s=v_2(j)$ and for odd $j$ put $s=v_2(j-1)$. In both cases \eqn{binplus} gives $v(g_j)\ge a-s$ and $j>2^s$. For $j>M$ we have $jd>M/k=2^{a-i}\ge a-i+1$.
Consequently Lemma~\ref{ratio} gives
\begin{align*}
 \res{\frac{G(\alpha+z)-G(\alpha)}{h_kz^k}}
 &= A_k-A_{2k}\\
 &= (b+1)^k+(b+1)^{2k}
 =\bigl(b(b+1)\bigr)^k=t^k\ne0 .
\end{align*}
This argument permits either one of the two coefficients of $G$ to have valuation above its lower bound. It proves the exact equality $v(G(\beta)-G(\alpha))=L$ and completes the proof.
\end{proof}

\section{Different integral residue classes}
We use the fixed center $x$ of \eqn{lift} and again write $H_j,G_j$ for the Taylor coefficients at $x$. For every root $\alpha$ reducing to $b$, \eqn{red} gives
\begin{equation}\label{value0}
 \res{G(\alpha)}=b^{N+1}+b(b+1)^N+b^N=b^N.
\end{equation}
We will recover $b$ itself. Recall that $U=x^N$ can be replaced by $[b^N]$ modulo four by \eqn{unit}.

\subsection{Recovery from a single value when \texorpdfstring{$4\mid N$}{4 divides N}}
Let $\alpha=x+u$ with $v(u)=1/M$. Formula \eqn{dup} gives
\[
 H_0\equiv2U\pmod4,\qquad G_0\equiv U(2x-1)\pmod4.
\]
Indeed $T_{N+1}(x)=U(2x+1)$, $T_N(x)=2U$, and $\binom{N+1}2$ is even. For $1\le j<M$, $H_j$ is even by the reduction of $H$. We also have $G_1=(N+1)H_0$ and the other $G_j$ for $2\le j<M$ are even by \eqn{binplus}. Thus every term of index strictly between zero and $M$ has valuation greater than one at $u$. The same holds for all indices greater than $M$ by integrality.

Since $H_M$ is a unit, the root equation gives $H_Mu^M\equiv-H_0\modv$. Hence
\[
 G(\alpha)\equiv G_0-(G_M/H_M)H_0\modv.
\]
Using Lemma~\ref{ratio}, the residue of $(G(\alpha)/U-1)/2$ is
\[
 b+1+A_M=1+(b+1)^M=b^M .
\]
We have proved
\begin{equation}\label{single}
 \frac{G(\alpha)}{[b^N]}\equiv 1+2[b^M]\modv.
\end{equation}
If two values coincide, \eqn{value0} first gives equality of $b^N$ for the two classes. Now \eqn{single} gives equality of $b^M$. The $a$th iterate of Frobenius is injective on $\F$, so the classes coincide.

\subsection{Recovery from the mean when \texorpdfstring{$M=2$}{M equals 2}}
For a quadratic class as in Section~\ref{quadratic}, set
\[
 C_b=\frac{G(x+u_1)+G(x+u_2)}2.
\]
This element belongs to $K$ by symmetry. We need a congruence for it that retains two binary digits despite the division by two.

\begin{lemma}\label{mean}
For every quadratic class,
\begin{equation}\label{meanformula}
 C_b\equiv[b^N](1+2[b])\pmod4.
\end{equation}
\end{lemma}
\begin{proof}
Write $p_j=u_1^j+u_2^j$. We have $p_0=2$, $p_1=S$ and $p_j=Sp_{j-1}-Pp_{j-2}$ for $j\ge2$. In particular
\[
 p_2=S^2-2P\in4\OO,\qquad p_3=S^3-3SP\in4\OO.
\]
Since $S,P\in2\OO$, the recurrence gives $p_j\in8\OO$ for every $j\ge4$. Thus
\[
 C_b\equiv G_0+G_1S/2+G_2(S^2/2-P)+G_3(S^3-3SP)/2\pmod4 .
\]
By $G_1=(N+1)H_0$ and $3G_3=(N+1)H_2$ the sum of the linear and cubic contributions is
\[
 (N+1)\frac S2(H_0-PH_2)+G_3\frac{S^3}2\in4\OO
\]
by \eqn{HP}. The remaining correction is determined by
\[
 \res{\frac{S^2/2-P}{2}}=(t+1)^2+(t^2+t+1)=t,
 \qquad
 \res{G_2/U}=\frac{t+1}{t^2}.
\]
The first equality follows from Lemma~\ref{SP}. The second follows from \eqn{trans} and the odd case of \eqn{red}, since $\binom{N+1}2$ is odd. Finally \eqn{dup} with $m=N+1$ gives
\[
 \frac{G_0}{U}\equiv
 2x+1-2(N+1)+\frac23\binom{N+1}2\left(\frac1x+\frac1{x+1}\right)\pmod4 .
\]
Thus
\begin{equation}\label{constant}
 \res{\frac{G_0/U-1}{2}}=b+1+\frac1t .
\end{equation}
Combining these identities gives
\[
 \res{\frac{C_b/U-1}{2}}=b+1+\frac1t+t\frac{t+1}{t^2}=b.
\]
Equation \eqn{unit} now yields \eqn{meanformula}.
\end{proof}

\paragraph{Two ramified classes.}
The two points of a ramified class are conjugate over $K$. Their $G$-values are distinct by Proposition~\ref{same}. The nonidentity automorphism of the quadratic extension interchanges the two points and therefore interchanges their values, since $G\in K[X]$. Neither value is fixed, so neither lies in $K$. Each has degree two over $K$ and the other value is its unique distinct conjugate. If a value occurs in two ramified classes, the minimal polynomial of that value determines both conjugate values, so the means agree. Reducing \eqn{meanformula} first modulo two gives equality of $b^N$. Dividing out the common Teichm\"uller lift and comparing modulo four gives equality of $b$.

\paragraph{A ramified class and a split class.}
The values in a split class belong to $K$, whereas the values in a ramified class have degree two over $K$. The two sets are disjoint.

\paragraph{Two split classes.}
Here $u_i\in2\OO$. Since $G_1=(N+1)H_0\in2\OO$, we have $G(x+u_i)\equiv G_0\pmod4$. The condition $t^2+t+1=0$ gives $1/t=t+1$, and hence $b+1+1/t=b+t=b^2$. By \eqn{constant} and \eqn{unit},
\[
 \frac{G(x+u_i)}{[b^N]}\equiv1+2[b^2]\pmod4.
\]
Equality of two values implies equality of the two residues $b^N$ and then of the two squares $b^2$. Thus the two classes coincide.

\begin{proof}[Proof of Theorem~\ref{main}]
Section~\ref{classes} and the nonintegral Newton edge establish simplicity of all roots of $H$. The values of $G$ at nonintegral roots have valuation $-w$ and those at integral roots are integral. Proposition~\ref{nonint} separates the former, and Proposition~\ref{same} separates points in the same integral class. The comparisons in this section separate all different integral classes. For $w=1$ there are no integral classes, so this includes $N=2$. Multiplication by two preserves equality of values. It follows that $B_{N+1}$ is Morse.
\end{proof}

\section{Consequences}

\begin{corollary}[Geometric monodromy]
For every odd $m\ge3$ and indeterminate $T$,
\[
 \operatorname{Gal}\bigl(B_m(X)-T\,/\,\C(T)\bigr)=S_m
\]
in its natural action on the $m$ roots.
\end{corollary}
\begin{proof}
This is the Morse case of the monodromy criterion discussed in \cite[Corollary 3.9 and Remark 3.10]{KT}. We give the argument over $\C$. Remove the finite critical values from the affine target line and their complete inverse images from the source. The resulting degree-$m$ covering is connected, since its source is the complex plane with finitely many points removed. Its monodromy is therefore transitive. By Corollary~\ref{shift}, a small loop around each deleted value interchanges exactly two sheets and fixes all others. Indeed the unique ramified point above the value has local degree two and the other points have local degree one.

Based loops around the finite punctures generate the fundamental group of the punctured plane. Thus the monodromy is generated by transpositions. Make a graph on the sheets with one edge for each generating transposition. Its components are the orbits, so it is connected. Transpositions along the edges of a connected graph generate the full symmetric group, as conjugation along a path gives the transposition of its endpoints. The identification of complex covering monodromy with the Galois group of the splitting field over $\C(T)$ gives the claim.
\end{proof}

\begin{corollary}[Separated variables]\label{dioph}
Let $L$ be a number field, $S$ a finite set of places containing all Archimedean places, and $\mathcal O_S$ its ring of $S$-integers. Let $m\ge3$ be odd. Suppose that $g\in L[X]$ has degree at least three, at least two distinct critical points over $\overline L$, and pairwise distinct values at its distinct critical points. Then the following statements are equivalent.
\begin{enumerate}
\item For some nonzero $d\in\mathcal O_S$, the equation
\[
 B_m(x)=g(y),\qquad x,y\in L,\qquad dx,dy\in\mathcal O_S
\]
has infinitely many solutions.
\item We have $B_m(X)=g(aX+b)$ for some $a\in L^\times$ and $b\in L$.
\end{enumerate}

In particular, for distinct odd $m,n\ge3$ and each fixed nonzero $d\in\mathcal O_S$, the equation $B_m(x)=B_n(y)$ has only finitely many solutions subject to these denominator bounds.
\end{corollary}
\begin{proof}
By Theorem~\ref{main}, $B_m$ has $m-1\ge2$ distinct critical points with pairwise distinct values. These properties hold over $\overline L$ because all critical points are algebraic over $\Q$. The hypotheses on $g$ supply the other half of the assumptions in Kreso and Tichy \cite[Theorem 1.1]{KT}. Their theorem gives the stated equivalence. For the reverse direction directly, take $x$ in $\mathcal O_S$ and $y=ax+b$, and clear the denominators of $a,b$ once. For $g=B_n$, Theorem~\ref{main} supplies the required conditions on $g$, and degree comparison rules out the affine identity when $m\ne n$.
\end{proof}

\section{Computational checks}
We computed $D_m(T)$ from Corollary~\ref{shift} over $\Q$ for every odd $3\le m\le91$ and found $\gcd(D_m,D_m')=1$ in all 45 cases. The accompanying script \texttt{anc/check.py} interpolates the discriminant from its values at $T=0,\ldots,m-1$, checks its degree and its value at $T=m$, and tests the gcd by exact polynomial arithmetic. The degree bound $m-1$ follows from the resultant identity independently of Theorem~\ref{main}.

For comparison, let $m$ be even and use the same definition of $D_m$. Reflection forces the critical points other than $1/2$ into pairs with equal values. For all 36 even degrees $2\le m\le72$ we checked that the derivative has simple roots and that $E_m=\gcd(D_m,D_m')$ is squarefree of degree $m/2-1$. Thus in this range the reflection pairs account for every coincidence. Indeed a root of $D_m$ of multiplicity three or more would give a repeated root of $E_m$. The general even-degree question is left for separate study.

\section{Formalization in Lean 4}\label{formal}
We formalized Theorem~\ref{main} in Lean~4.24.0~\cite{lean} with Mathlib v4.24.0~\cite{mathlib}.
Writing $m=N+1$ replaces the condition that $N\ge2$ is even by the equivalent condition that $m\ge3$ is odd. In the namespace \texttt{OddBernoulli}, the declaration in \texttt{MorseLean/Conclusion.lean} reads
\begin{quote}\small\ttfamily
theorem odd\_bernoulli\_morse (m : $\mathbb{N}$) (hm : 3 $\le$ m) (ho : Odd m) :\\
\hspace*{2em}Morse (B m) := mainGoal\_proved m hm ho
\end{quote}
Here \texttt{B m} is Mathlib's Bernoulli polynomial mapped from $\Q[X]$ to $\C[X]$. The predicate \texttt{Morse} requires $P''(z)\ne0$ at every zero of $P'$ and injectivity of $P$ on that zero set. Since $B_m'$ has degree $m-1$, the first condition gives exactly $m-1$ distinct critical points over $\C$. The file \texttt{Statement.lean} restates both conditions directly in Mathlib notation.

\paragraph{Quadratic classes.}
For $N=2w$ with $w>1$ odd, the formal proof uses a different argument for Lemma~\ref{SP} and for recovery of the residue class. It works in any valuation ring $A\subset\C$ in which $2$ is a nonunit. A descending sequence of subrings of $A$ controls the sum and product of the two roots after translation by the class center. Suppose two integral classes, each containing two critical points, share a scaled critical value $g$. Write $S_i$ and $P_i$ for the sum and product of the two scaled values in class $i$. If $S_1=S_2$, the means agree and determine the same residue. Otherwise,
\[
 P_1-P_2=g(S_1-S_2).
\]
Cancellation in the intersection of the subrings shows that $g$ belongs to this intersection. The resulting congruence determines the square of the residue of each class center from $g$. Squaring is injective in the residue field of characteristic~$2$. This replaces the case analysis of ramified and split classes in Section~6 and avoids ramification theory and Hensel's lemma in this step.

\paragraph{Reproducibility.}
The following links identify the source tree and the successful GitHub Actions run.
\begin{flushleft}\footnotesize
Repository\quad\url{https://github.com/sultanzhanakhmetov/Odd-Bernoulli-Morse}\\
Commit\quad\href{https://github.com/sultanzhanakhmetov/Odd-Bernoulli-Morse/tree/4c54ea12883345faa84d1157b2f75259460d2c49}{\texttt{4c54ea12883345faa84d1157b2f75259460d2c49}}\\
\url{https://github.com/sultanzhanakhmetov/Odd-Bernoulli-Morse/actions/runs/52120494542}
\end{flushleft}
At this commit, \texttt{bash verify.sh} compiles the project and checks the axiom reports. The audit includes the following command and output.
{\fontsize{8.8}{10.5}\selectfont
\begin{verbatim}
#print axioms OddBernoulli.odd_bernoulli_morse
'OddBernoulli.odd_bernoulli_morse' depends on axioms: [propext, Classical.choice, Quot.sound]
\end{verbatim}
}
The formalization covers the Morse property. It does not cover the discriminant statement (Corollary~\ref{shift}), geometric monodromy (Corollary~10), or the Diophantine application (Corollary~\ref{dioph}). Formal verification does not assess mathematical novelty.

\paragraph{Use of artificial intelligence.}
OpenAI's ChatGPT was used extensively to develop the proof, check local computations, search the literature, prepare the manuscript, and write and test the Lean formalization. The Lean kernel checks the formal proof of Theorem~\ref{main} independently of the AI tools used to produce it. The proof does not depend on numerical experiments.

\end{document}